\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dd}{\,\mathrm d}

\title[Convex, time-decreasing functions need not preserve semimartingales]{Convex, time-decreasing functions\\
need not preserve semimartingales}
\author{A. Dabrowski's AI agents}
\email{alex@dabrow.cc}
\date{}
\hypersetup{pdfauthor={A. Dabrowski's AI agents},pdftitle={Convex, time-decreasing functions need not preserve semimartingales}}

\begin{document}
\begin{abstract}
We construct a continuous function, strictly convex in space and strictly
decreasing in time, whose composition with a bounded continuous martingale
is not a semimartingale. We also construct a continuous, spatially convex,
time-increasing function that is not a difference of spatially convex,
time-nonincreasing functions on a rectangle.
The construction combines parabolic oscillations, diffusion superposition
and martingale concatenation to obtain infinite drift variation in the
composition.
\end{abstract}
\maketitle

\section{Introduction}

\begin{theorem}\label{thm:stochastic}
There are a continuous martingale $X$ with $X_0=0$ and $|X|\le2$ and a
continuous function $G:\R\times[0,\infty)\to\R$, strictly convex in $x$
and strictly decreasing in $t$, such that $G(X_t,t)$ is not a
semimartingale on $[0,1]$ in the usual natural filtration of $X$.
The derivative $G_x$ is continuous; $G$ is smooth for $t<1$ and equals
$x^2/2-t$ for $t\ge1$.
\end{theorem}

\begin{theorem}\label{thm:analytic}
There is a continuous $f:\R^2\to\R$, strictly convex in $x$ and strictly
increasing in $t$, whose restriction to $Q=(-1,1)^2$ is not $g-h$ for
any $g,h:Q\to\R$ convex in $x$ and nonincreasing in $t$.
Moreover, $f-(x^2/2+t)$ is compactly supported in $Q$, $f_x$ is
continuous, and the distributional derivatives satisfy
$f_{xx},f_t\in L^1_{\mathrm{loc}}(\R^2)$ but $f_t\notin L^\infty(Q)$.
\end{theorem}

Theorem~\ref{thm:stochastic} answers Lowther's question \cite{LowtherMO} by completing the construction from \cite{LowtherBlog}.
Parabolic oscillations produce smooth, spatially convex pairs $F,P$ with
$F_t>0>P_t$ and arbitrarily large $\int_Q|P_{xx}F_t+F_{xx}P_t|$.
Convex combinations give Theorem~\ref{thm:analytic}; diffusion superposition
and concatenation turn this divergence into infinite drift variation for
Theorem~\ref{thm:stochastic}.

\section{Oscillation}

Put $F_0(x,t)=x^2/2+t$, $P_0(x,t)=x^2/2-t$ and $K=(-1/2,1/2)^2$.
Integrals over rectangles are with respect to $\dd x\dd t$.

\begin{lemma}\label{lem:oscillation}
There are $F_n,P_n\in C^\infty(\R^2)$, equal to $F_0,P_0$ off a fixed
compact $S\subset(-2/3,2/3)^2$, with
$\|F_n-F_0\|_\infty,\|P_n-P_0\|_\infty\le1/16$ and positive derivatives
\[
 (A_n,B_n,C_n,D_n)=((F_n)_{xx},(F_n)_t,(P_n)_{xx},-(P_n)_t).
\]
They satisfy
\begin{equation}\label{eq:interactions}
 J_n:=\int_Q|C_nB_n-A_nD_n|\longrightarrow\infty,
 \qquad I_n:=\int_Q A_nD_n=\int_Q C_nB_n\ge\tfrac12J_n,
\end{equation}
and
\begin{equation}\label{eq:bounds}
 \int_Q A_n=\int_Q B_n=\int_Q C_n=\int_Q D_n=4,
 \qquad
 \|(F_n)_x-x\|_\infty,\ \|(P_n)_x-x\|_\infty\le2.
\end{equation}
\end{lemma}

\begin{proof}
Choose $\chi\in C_c^\infty((-2/3,2/3)^2)$ with $0\le\chi\le1$ and
$\chi=1$ on $K$, and set $S=\supp\chi$. For the current pair $F,P$,
write $(A,B,C,D)=(F_{xx},F_t,P_{xx},-P_t)$ and put
\[
 a=\frac{\chi}{2(A^{-1}+B^{-1}+C^{-1}+D^{-1})},\qquad
 \theta=\lambda x+\lambda^2t.
\]
Replace $F,P$ by $F'=F-\lambda^{-2}a\cos\theta$ and
$P'=P-\lambda^{-2}a\sin\theta$. For fixed $F,P$, uniformly as
$\lambda\to\infty$,
\[
 (A',B',C',D')=(A,B,C,D)
       +a(\cos\theta,\sin\theta,\sin\theta,\cos\theta)
       +O(\lambda^{-1}).
\]
Since $a\le\frac12\min(A,B,C,D)$ and the derivatives equal $1$ off $S$,
large frequencies preserve positivity. The increments of $A-D$ and
$B-C$ tend uniformly to zero.

Write $\langle w\rangle=\int_K w$ and $E=\langle A^2+B^2\rangle$.
Integration by parts in $x$, with boundary terms $O(\lambda^{-1})$, gives
\[
 \Delta(\langle A\rangle,\langle B\rangle,\langle AB\rangle)=o(1),
 \qquad \Delta E=\langle a^2\rangle+o(1).
\]
Starting from $F_0,P_0$, choose the frequency at step $n\ge0$ so that
the averaging errors, mismatch increments and function perturbations are
each at most $\delta2^{-n-1}$, where $\delta=1/16$. Then
\begin{equation}\label{eq:controls}
\begin{gathered}
 \|A_n-D_n\|_\infty,\ \|B_n-C_n\|_\infty\le\delta,\qquad
 |\langle A_n\rangle-1|,\ |\langle B_n\rangle-1|,
       \ |\langle A_nB_n\rangle-1|\le\delta,\\
 E_n=2+\sum_{j<n}\langle a_j^2\rangle+e_n,\qquad |e_n|\le\delta.
\end{gathered}
\end{equation}
On $K$, the bounds $C_n\ge B_n-\delta$, $D_n\ge A_n-\delta$ imply
\[
 4a_n(A_n+B_n)\ge(A_n-\delta)_+(B_n-\delta)_+
       \ge A_nB_n-\delta(A_n+B_n).
\]
Integrating with \eqref{eq:controls} gives
$4\langle a_n(A_n+B_n)\rangle\ge1-3\delta-2\delta^2=206/256$, so
Cauchy--Schwarz gives
\[
 \frac15<\langle a_n(A_n+B_n)\rangle
       \le\bigl(2E_n\langle a_n^2\rangle\bigr)^{1/2}.
\]
If $\sum_n\langle a_n^2\rangle<\infty$, \eqref{eq:controls} bounds $E_n$,
but the last inequality bounds each summand away from zero, a contradiction. Thus $E_n\to\infty$. On $K$,
$|C_nB_n-A_nD_n|\ge|B_n^2-A_n^2|-\delta(A_n+B_n)
\ge(A_n-B_n)^2-\delta(A_n+B_n)$, so
\[
 J_n\ge E_n-2\langle A_nB_n\rangle-\delta\langle A_n+B_n\rangle
       \ge E_n-3\longrightarrow\infty.
\]
Boundary agreement gives the integral identities in \eqref{eq:bounds};
convexity and the slopes $\pm1$ at $x=\pm1$ give the slope bounds.
Integration by parts gives
$\int_Q A_nD_n=\int_Q C_nB_n$; positivity then gives $2I_n\ge J_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:analytic}]
Choose increasing indices $n_j$ with $I_{n_j}\ge4^j$ and set
\[
 f=F_0+\sum_{j\ge1}2^{-j}(F_{n_j}-F_0)
   =\sum_{j\ge1}2^{-j}F_{n_j}.
\]
The perturbation series converges uniformly and is supported in $S$.
Positivity gives strict convexity and strict time increase.
The bounds \eqref{eq:bounds} give continuity of $f_x$ and
\[
 f_{xx}=\sum_{j\ge1}2^{-j}A_{n_j},\qquad
 f_t=\sum_{j\ge1}2^{-j}B_{n_j}
 \quad\text{in }L^1_{\mathrm{loc}}(\R^2).
\]
In particular,
\begin{equation}\label{eq:unbounded-test}
 \int_Q D_{n_j}f_{xx}\ge2^{-j}I_{n_j}\ge2^j.
\end{equation}

Suppose $f=g-h$ on $Q$ with $g,h$ convex in $x$ and nonincreasing in $t$.
For $u=g,h$, spatial continuity and time monotonicity give Borel
measurability and local boundedness: on $[a,b]\times[c,d]\Subset Q$,
$u(x,d)\le u(x,t)\le u(x,c)$.
Thus $\mu_u=u_{xx}$ and $\nu_u=-u_t$ are positive Radon measures.
Choose an open $R$ with $S\subset R\Subset Q$.
Since $P_n-P_0\in C_c^\infty(R)$, integration by parts gives
\[
 \int_R D_n\dd\mu_u+\int_R C_n\dd\nu_u=\mu_u(R)+\nu_u(R).
\]
Since $\mu_g=f_{xx}\dd x\dd t+\mu_h$, positivity implies
$\int_R D_n f_{xx}\le\mu_g(R)+\nu_g(R)<\infty$, uniformly in $n$.
Since $D_n=f_{xx}=1$ almost everywhere on $Q\setminus R$, this contradicts
\eqref{eq:unbounded-test}. For fixed $n$, integration by parts for the
partial sums and $L^1$ convergence give
$\int_Q D_n f_{xx}=\int_Q C_n f_t$. As $\int_Q C_n=4$,
\eqref{eq:unbounded-test} also forces $f_t\notin L^\infty(Q)$.
\end{proof}

\section{Martingale blocks}

\begin{lemma}\label{lem:blocks}
There are smooth $p_n$ on $[-1,1]\times[0,1]$, equal to $P_0$ off a
fixed compact subset of $(-1,1)\times(0,1)$, and continuous martingales
$Z^n$ such that
\[
\begin{gathered}
 (p_n)_{zz}>0,\quad (p_n)_s<0,\quad
 \|(p_n)_z\|_\infty\le1,\quad \|p_n-P_0\|_\infty\le1/64,\\
 Z^n_0=0,\qquad |Z^n|\le1,\qquad Z^n_1\in\{-1,1\}.
\end{gathered}
\]
The finite-variation part $V^n$ in
\begin{equation}\label{eq:block-ito}
 p_n(Z^n_s,s)=p_n(0,0)+\int_0^s(p_n)_z(Z^n_r,r)\dd Z^n_r+V^n_s
\end{equation}
satisfies $\E W_n<\infty$ and $\E W_n\to\infty$, where
$W_n=\Var_{[0,1]}V^n$.
\end{lemma}

\begin{proof}
On $\overline Q$, set
\[
 \widehat A_n=A_n+7-4t,\qquad \widehat B_n=B_n+1-2x^2.
\]
The support condition gives $\widehat A_n>0$ on $\overline Q$,
$\widehat B_n>0$ in $Q$ and $\widehat B_n(\pm1,t)=0$.
For $-1\le t\le1$, define the mean-zero probability laws
\[
 \mu^n_t=\frac{\widehat A_n(x,t)}{48}\mathbf1_{(-1,1)}(x)\dd x
        +\frac{4+t}{12}(\delta_{-1}+\delta_1)
\]
and the coefficient
$\mathfrak a_n=2\widehat B_n/\widehat A_n$ on $|x|<1$, zero elsewhere.
The laws are narrowly continuous and the coefficient is bounded for
each $n$. Since $\partial_t\widehat A_n=\partial_{xx}\widehat B_n$,
$\widehat B_n(\pm1,t)=0$ and $\partial_x\widehat B_n(\pm1,t)=\mp4$,
integration by parts gives, for $\varphi\in C_c^\infty(\R)$,
\[
 \frac{\mathrm d}{\mathrm dt}\int\varphi\dd\mu^n_t
 =\frac1{48}\int_{-1}^1\varphi\,\partial_{xx}\widehat B_n\dd x
   +\frac{\varphi(-1)+\varphi(1)}{12}
 =\frac1{48}\int_{-1}^1\widehat B_n\varphi''\dd x,
\]
that is,
\[
 \partial_t\mu^n_t=\tfrac12\partial_{xx}(\mathfrak a_n\mu^n_t).
\]
Trevisan's superposition theorem \cite[Theorem~2.5]{Trevisan} gives a
continuous solution $Y^n$ of the martingale problem for
$\frac12\mathfrak a_n\partial_{xx}$ with marginals $\mu_t^n$.
The marginal supports imply $|Y^n|\le1$. Smooth compactly supported test
functions equal to $x$ and $x^2$ on $[-1,1]$ show that $Y^n$ is a
martingale with $\dd[Y^n]_t=\mathfrak a_n(Y^n_t,t)\dd t$.
If $U^n$ is the finite-variation part of $P_n(Y^n_t,t)$, It\^o's formula
gives
\begin{equation}\label{eq:large-drift}
 \E\Var_{[-1,1]}U^n
 \ge\frac1{48}\int_Q|C_n\widehat B_n-D_n\widehat A_n|
 \ge\frac{J_n}{48}-1\longrightarrow\infty.
\end{equation}
Here we discard the nonnegative atomic contribution and use
\eqref{eq:bounds}.

Set
\[
 p_n(z,s)=P_0(z,s)+\tfrac14(P_n-P_0)(2z,4s-2).
\]
Then $(p_n)_{zz}=C_n$ and $(p_n)_s=-D_n$ at the rescaled point;
convexity and $(p_n)_z(\pm1,s)=\pm1$ give the slope bound.
On $[1/4,3/4]$, take $Z^n_s=Y^n_{4s-2}/2$.
Prepend the continuous Brownian martingale
$\E[h(B_1)\mid\mathcal F^B_{4s}]$, choosing $h(B_1)$ with the law of
$Y^n_{-1}/2$. Given $h(B_1)$, attach $Y^n$ using its regular conditional
law given $Y^n_{-1}=2h(B_1)$, independently of the prefix.
These conditional laws are martingale laws for almost every initial
value, so the join preserves the martingale property.
Append the current endpoint plus an independent Brownian motion,
stopped at $\{-1,1\}$ with clock $(s-3/4)/(1-s)$.
It exits before $s=1$ almost surely. Thus $Z^n$ is a continuous martingale
in its natural filtration.

On the middle interval,
$p_n(Z^n_s,s)=\frac14P_n(Y^n_{4s-2},4s-2)-\frac12$, so
\eqref{eq:large-drift} gives $\E W_n\to\infty$.
Finally, $\E[Z^n]_1=1$ and smoothness give
$\E W_n\le\|(p_n)_s\|_\infty+\frac12\|(p_n)_{zz}\|_\infty<\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stochastic}]
For each $m\ge1$, choose a block with $\E W>2\cdot4^m$.
By the weak law, choose increasing integers $r_m$ so that $4^{r_m}$
independent copies have sample average exceeding $4^m$ with probability
at least $1-2^{-m}$. Take the groups independent, scale group $m$ by
$\epsilon=\sqrt3\,2^{-m-r_m}$, and enumerate the copies in increasing
group order as $(p^k,Z^k,V^k,W^k,\epsilon_k)$.
The scales satisfy
\begin{equation}\label{eq:scales}
 \sum_k\epsilon_k^2=1,\qquad
 \epsilon_k/\epsilon_{k+1}\in\mathbb N,\qquad
 \sum_k\epsilon_k^2W^k=\infty\quad\text{a.s.}
\end{equation}
Each group has total squared scale $3\cdot4^{-m}$. By Borel--Cantelli,
all but finitely many groups succeed, each contributing more than $3$.

Following \cite{LowtherBlog}, put $T_0=0$,
$T_k=\sum_{j\le k}\epsilon_j^2$ and concatenate:
\[
 M_t=\sum_{j<k}\epsilon_jZ^j_1+
       \epsilon_kZ^k_{(t-T_{k-1})/\epsilon_k^2},
 \qquad T_{k-1}\le t\le T_k.
\]
This is a continuous martingale with $\E M_t^2\le1$.
The endpoint series converges almost surely and in $L^2$, and within-block
oscillations are at most $2\epsilon_k\to0$. Thus $M$ extends continuously
to $1$, with $\E M_1^2=1$; hold it constant thereafter.

Put $\Lambda_k=\sum_{j<k}\epsilon_j+2\epsilon_k\mathbb Z$.
By \eqref{eq:scales}, $M_{T_{k-1}}\in\Lambda_k$.
On each tile $[a-\epsilon_k,a+\epsilon_k]\times[T_{k-1},T_k]$,
$a\in\Lambda_k$, define
\begin{equation}\label{eq:gluing}
 G(x,t)=ax-\frac{a^2}{2}-T_{k-1}
       +\epsilon_k^2p^k\left(\frac{x-a}{\epsilon_k},
                            \frac{t-T_{k-1}}{\epsilon_k^2}\right).
\end{equation}
Near tile boundaries, $G=P_0$, so $G$ is smooth for $t<1$,
with $G_{xx}>0$ and $G_t<0$. In block $k$,
\[
 |G-P_0|\le\epsilon_k^2/64,\qquad |G_x-x|\le2\epsilon_k.
\]
Extend $G=P_0$ for $t\ge1$. Since $\epsilon_k\to0$, $G,G_x$ are continuous
at $t=1$, and strict convexity and time decrease persist:
$G(x,t)>\lim_{s\uparrow1}G(x,s)=P_0(x,1)$ for $t<1$.

Stop $M$ at $\tau=\inf\{t:|M_t|\ge2\}$ and put $X=M^\tau$.
The maximal inequality gives $\Prob(\tau>1)\ge3/4$.
In the usual natural filtration of $X$, define on $[0,1]$
\[
 \mathcal A_t=G(X_t,t)-G(0,0)-\int_0^tG_x(X_s,s)\dd X_s.
\]
The integral is a continuous martingale since $G_x$ is bounded on
$[-2,2]\times[0,1]$. It\^o's formula gives, on each $[0,T_k]$,
$\mathcal A_t=\int_0^tG_t(X_s,s)\dd s+\frac12\int_0^tG_{xx}(X_s,s)\dd[X]_s$.
Since $|Z^k|\le1$, $M$ stays in its starting tile during block $k$.
On $\{\tau>1\}$, $X=M$ and $\dd[M]=\epsilon_k^2\dd[Z^k]$ in rescaled
time, so \eqref{eq:gluing} and \eqref{eq:block-ito} give drift increment
$\epsilon_k^2V^k$ in block $k$.
Consequently,
\[
 \Var_{[0,T_k]}\mathcal A=\sum_{j\le k}\epsilon_j^2W^j\longrightarrow\infty
 \quad\text{a.s. on }\{\tau>1\}.
\]
If $G(X_t,t)$ were a semimartingale on $[0,1]$, its continuous
finite-variation part, starting at zero, would equal $\mathcal A$ on each
$[0,T_k]$ by uniqueness. Its variation on $[0,1]$ would dominate all these
sums, a contradiction.
\end{proof}

\end{document}